\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,xcolor}
\usepackage{xurl}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[section]{placeins}
\usepackage{needspace}
\definecolor{hubblue}{HTML}{21618C}
\definecolor{crossorange}{HTML}{B45F06}
\definecolor{pinred}{HTML}{B03A48}
\definecolor{pinteal}{HTML}{117864}
\definecolor{pinpurple}{HTML}{7040A0}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}

\title{Worst-Case and Generic Dimensional Thresholds\\for Squared-Distance Optimization}
\author{Marc Harary}
\date{November 28, 2026}
\hypersetup{pdftitle={Worst-Case and Generic Dimensional Thresholds for Squared-Distance Optimization},pdfauthor={Marc Harary}}
\begin{document}
\maketitle
\begin{abstract}
We study the dimension required for a benign squared-stress landscape on
a fixed observation graph. If the graph has treewidth $k$, then outside
a proper algebraic set of edge targets, every second-order stationary
point is globally optimal simultaneously in every dimension $d\ge k$.
This contrasts with a sparse worst-case obstruction: graphs of maximum
degree three and treewidth at most four have planar-realizable targets
with nonglobal local minima in dimension $n/6$. Thus treewidth controls
a generic sufficient dimension, whereas the worst-case threshold can
grow linearly even with bounded treewidth and degree. We also prove a deterministic sufficient bound of
one plus the maximum block cycle rank for smooth convex measurement
losses, and show that planar-realizable book targets attain it. The
generic proof combines fixed-stress Hessian inertia, separator rotations,
and elimination of the stress matrix along a tree decomposition. As a
corollary, full-rank teacher Jacobians transfer generic benignness to
planar Gaussian perturbations of the sparse family at every positive
scale. A supporting estimate bounds average squared stress at second-order
stationary points in terms of degree, dimension, and teacher radius.
\end{abstract}

\section{Introduction}\label{introduction}

Given squared distances on the edges of a finite simple graph $G=(V,E)$,
a standard fitting objective is

\[
D_G(Y)_{ij}=\|y_i-y_j\|^2,\qquad F_b(Y)=\tfrac12\|D_G(Y)-b\|_2^2,\qquad Y\in\mathbb R^{n\times d}.
\]

Here $n=|V|$ and $d$ is the optimization dimension. Increasing $d$ enlarges
the set of realizable distance vectors, but it also changes the
nonconvex landscape of the parametrized objective. How much dimension
does the observation graph require before every second-order stationary
point (SOSP) is globally optimal?

Our main positive result, Theorem~\ref{thm:generic}, answers this question
for generic targets in terms of treewidth. For every graph of treewidth
$k\ge1$, there is a nonzero polynomial on $\mathbb R^E$ such that,
outside its zero set, every SOSP is globally optimal in every dimension
$d\ge k$, simultaneously. Global optimality is with respect to
configurations of all Euclidean dimensions. The theorem covers every
stationary configuration with PSD Hessian, including configurations with
collapsed or affinely deficient separators.

The contrast with worst-case targets is substantial.
Theorem~\ref{thm:sparse} constructs, for every $d\ge2$, a graph on $6d$
vertices with maximum degree three and treewidth at most four, together
with planar-realizable targets, that has a nonglobal local minimum in
dimension $d$. Hence no function of treewidth, maximum degree, and
teacher dimension alone can bound the worst-case all-higher-dimension
threshold. On these same graphs, Theorem~\ref{thm:generic} makes dimension
four sufficient for almost every edge-target vector. Different graph
parameters therefore govern the two landscape regimes: bounded treewidth
is sufficient generically, but permits a linear worst-case obstruction
even when degree and teacher dimension are also bounded.

\paragraph{Deterministic bounds and sharp examples.}
Theorem~\ref{thm:cycle} proves that $d>\beta_{\rm block}(G)$ is sufficient
for every SOSP to be global for any $C^2$ convex function of the measured
squared distances. Here $\beta_{\rm block}$ is the maximum cycle rank of
a biconnected block. Theorem~\ref{thm:book} shows this bound is sharp:
short-hub targets on an $m$-leaf book graph have exact realization
dimension two, but their thresholds for globality of all local minima
and of all SOSPs both equal $m+1=n-1$. The bounded-degree construction
then shows that neither bounded treewidth nor bounded degree removes the
worst-case dimensional obstruction.

\paragraph{Geometric perturbations as a corollary.}
The sparse family has a full-row-rank planar distance Jacobian almost
everywhere. Independent Gaussian perturbations of its planar teacher
points, at any positive scale, therefore make every SOSP global in every
dimension at least four, almost surely. This gives a geometric
interpretation of the structural separation: the perturbed edge targets
are correlated and remain consistent. The conclusion is qualitative
benignness; it supplies no iteration bound or quantitative dependence on
the noise scale.

\paragraph{A supporting approximation bound.}
For consistent targets with teacher norms at most $R$ and maximum degree
$\Delta$, Theorem~\ref{thm:approximate} gives
$F_b(Y)/|E|\le18R^4(\Delta/d)^2$ at every SOSP. This estimate concerns
average residual. Its radius dependence is essential to interpreting it:
the unscaled sparse construction has growing teacher radius, and its
positive-loss gap decreases with size. The estimate complements the exact
landscape results rather than quantifying their worst-case separation.

\paragraph{Proof strategy.}
Our aim is to prove that the stress matrix at a generic SOSP is
positive semidefinite. Eliminating a vertex with a positive diagonal
entry is straightforward. The difficulty is a zero diagonal entry.
After removing such a vertex, a motion of the remaining vertices need
not extend to a motion of the original configuration. We show that it
extends after rotating a branch about its separator. The rotation
may depend on the motion.

Two facts justify this freedom. First, a single exceptional polynomial
excludes bad targets at \emph{all} stationary configurations.
Lemma~\ref{lem:generic-nullity} uses this uniformity to show that the
Hessian has constant inertia on each connected set of stationary
configurations with fixed measurements. Second, at an SOSP the force
exerted by a branch on its separator lies in the separator's direction
space whenever its codimension is at least two. Thus the entire
rotation stays stationary, so the inertia argument applies
(Lemma~\ref{lem:separator-rotations}). This lets us eliminate even the
zero diagonal entries and prove positivity by induction
(Lemma~\ref{lem:stress-elimination}).

\subsection{Related work}\label{related-work}

\paragraph{Squared-stress landscapes and dimension relaxation.}
Spurious minima of squared stress and the universal sufficient dimension
$n-1$ are established background \cite{song,cmrb}.
Criscitiello, McRae, Rebjock, and Boumal give complete-data bounds for
arbitrary and random teachers \cite{cmrb}; Criscitiello subsequently
proves a complete-data bound $d\ge2(D+1)$ in teacher dimension $D$
\cite{doubling}. A later preprint of Yan and Zhao states the exact
complete-data conclusion for every $d>D$ \cite{yan}.
For incomplete graphs, Criscitiello's thesis already exhibits failure of
the extra-dimension intuition \cite[\S8.7.3]{thesis} and gives a dense
incomplete-graph random-teacher guarantee in \S8.8. Our comparison is
between deterministic graph bounds and generic bounds on fixed sparse
families, including a degree-three family with planar teachers.

\paragraph{Graph realizability.}
Belk and Connelly explain classical partial-$k$-tree realizability through
clique gluing \cite[\S3]{belk}: every edge-distance vector realizable in
any dimension is realizable in dimension $k$. This supplies a
low-dimensional global competitor, but it does not ensure a local lift
of nearby distance vectors at a given configuration.
Theorem~\ref{thm:book} separates these two questions even on treewidth-two
graphs. For Theorem~\ref{thm:generic} we only need to extend
first-order motions, and we may first change the configuration while
preserving the measured distances and second-order stationarity.

\paragraph{Smooth parametrizations.}
Levin, Kileel, and Boumal characterize when a smooth lift preserves local
minima or maps second-order stationary points to stationary points of
the image problem \cite{lkb}. Their criteria concern the parametrization
and hold for all admissible costs. In our setting the image of $D_G$ is
convex for $d\ge k$, by realizability and the convex Gram formulation.
Nevertheless, the book examples show that this dimension condition does
not give pointwise landscape preservation everywhere. The generic proof
instead uses the target to control stationary fibers and moves within
such a fiber to extend first-order motions.

\paragraph{Formation control.}
Chen, Belabbas, and Ba\c{s}ar characterize stable equilibria on planar
triangulated Laman graphs for a class of interaction laws
\cite{formation}. Their assumptions require a collision barrier and
strict increase of $t f(t)$ for the scalar force law $f$.
For squared stress, $f(t)=t^2-b$ up to a positive factor, so
$(t f(t))'=3t^2-b$ changes sign for $b>0$ and the potential is finite at
collision. Their theorem therefore does not cover the quartic objective
or its collapsed configurations. This difference matters already for
the book obstruction, whose two adjacent hubs coincide at the bad
minimum.

\subsection{Notation and stress certificates}\label{problem-and-notation}

The target vector \(b\) may be arbitrary, or \textbf{consistent}:
\(b=D_G(X)\) for some Euclidean teacher \(X\). The latter assumption
does not assert uniqueness of recovery. In particular, nonadjacent
vertices are permitted to coincide; no planarity or injectivity
constraint is imposed on realizations.

A second-order stationary point (SOSP) has zero gradient and PSD
Hessian. Distinguish the least dimension needed for exact realization,
the threshold beyond which every local minimum is global, and the
(potentially stronger) threshold beyond which every SOSP is global. All
threshold statements below concern \emph{every dimension at or above}
the indicated threshold. A generic target statement refers to
Lebesgue-almost every \(b\) in the stated parameter space.

With \(B\) an oriented edge-by-vertex incidence matrix, put
\(L_w=B^\top\operatorname{diag}(w)B\). For \(F(Y)=\Phi(D_G(Y))\),
\(w=\nabla\Phi(D_G(Y))\), and \(J=\mathrm dD_G(Y)\), differentiation
gives

\[
\nabla F(Y)=2L_wY,\qquad H[V,V]=2\operatorname{tr}(V^\top L_wV)+(JV)^\top\nabla^2\Phi(D_G(Y))JV.
\]

For half squared stress, \(w=r=D_G(Y)-b\), and the second term is
\(\|JV\|^2\). If \(\Phi\) is convex, stationarity and \(L_w\succeq0\)
certify global optimality among configurations of \emph{all} dimensions.
Indeed, convexity and \(L_wY=0\) give

\[
F(Y')-F(Y)\ge w^\top(D_G(Y')-D_G(Y))=\operatorname{tr}(Y'^\top L_wY')\ge0.
\]

We will use this standard signed-stress certificate throughout.

\section{Cycle-rank bound}\label{theorem-a-cycle-rank-upper-bound}

Let \(\beta(G)=|E|-|V|+c(G)\), where \(c(G)\) is the number of
components. Let \(\beta_{\rm block}(G)\) be the maximum cycle rank of
its biconnected blocks (bridges have rank zero; use zero for an edgeless
graph).

\begin{theorem}[Cycle rank]\label{thm:cycle}
For any twice continuously differentiable convex
\(\Phi\), every SOSP of \(\Phi(D_G(Y))\) is globally optimal among all
Euclidean dimensions whenever \(d>\beta_{\rm block}(G)\). More
generally, without convexity, every stationary point in this range has
PSD signed stress or a negative Hessian direction.
\end{theorem}

\begin{proof}
\emph{Step 1. Circulation rank.}
First consider the whole graph with \(d>\beta(G)\). Let
\(C\) have rows forming a basis for \(\ker B^\top\), so
\(\ker C=\operatorname{im} B\). Set \(Z=BY\), and separate edges into
\(A=\{e:w_e\ne0\}\) and \(I=E\setminus A\). Put
\(q=\operatorname{rank}C_I\), where the subscript denotes columns.
Stationarity gives \(B^\top\operatorname{diag}(w)Z=0\). Each coordinate
of the edge-force field is a circulation supported on \(A\), whose space
has dimension \(\beta-q\): it consists of \(C^\top t\) with
\(C_I^\top t=0\). Since the active weights are nonzero,
\(\operatorname{rank} Z_A\le\beta-q\).

\emph{Step 2. A direction in the full measurement kernel.}
Select \(q\) inactive edges \(I_0\subseteq I\) whose columns span
\(C_I\). The edge displacements in \(A\cup I_0\) span at most \(\beta\)
dimensions. Choose a unit spatial vector \(u\) perpendicular to all of
them. If the stress is not PSD, choose \(v\) with \(v^\top L_wv<0\). Set
\(h_A=(Bv)_A\), \(h_{I\setminus I_0}=0\), and solve
\(C_{I_0}h_{I_0}=-C_A(Bv)_A\); the latter is possible since
\(-C_A(Bv)_A=C_I(Bv)_I\). Then \(h=Bx\) for some \(x\). The variation
\(V=xu^\top\) has \(JV=0\) on every edge, and

\[
H[V,V]=2\sum_e w_e h_e^2=2v^\top L_w v<0.
\]

This argument explicitly handles zero-stress edges, which must not be
silently discarded from the measurement Jacobian.

\emph{Step 3. Pass to biconnected blocks.}
Every circulation is a sum of circulations
within biconnected blocks; restriction to a block preserves equilibrium.
If the total stress is not PSD, some block has a negative stress
direction. Apply the preceding construction within that block. Extend
its variation constantly through each component attached at an
articulation vertex, leaving all edge changes outside the block zero.
The Hessian value stays negative, even for a nonseparable \(\Phi\),
because the entire first-order distance change is zero. Apply the PSD
stress certificate to conclude.
\end{proof}

The bound is sufficient, not an exact graph-by-graph characterization.
It can be weaker than the universal dimension bound \(n-1\).

\section{Sharpness on books}\label{theorem-b-sharpness-and-an-arbitrarily-large-dimensional-gap}

The book graph \(B_m\) consists of hubs \(a,b\) joined by an edge and
\(m\) leaves adjacent to both hubs, with no leaf-leaf edges. Thus
\(n=m+2\), treewidth 2, cycle rank \(m\).

\begin{theorem}[Sharpness on books]\label{thm:book}
For every \(m\ge2\), the book \(B_m\) has consistent
targets of exact realization dimension two for which a nonglobal local
minimum exists in optimization dimension \(m=n-2\). Both
all-higher-dimension thresholds, for every local minimum to be global
and for every SOSP to be global, equal \(m+1=n-1\).
\end{theorem}

\begin{proof}
\emph{Realizability.}
Set the spoke squared targets to 1 and the hub squared target to
\(r=1/4\). These are exactly realizable in the plane: hubs at
\((\pm\sqrt r/2,0)\), all leaves at \((0,\sqrt{1-r/4})\). The triangle
constraints cannot be realized on a line because the two unit spokes
imply hub separation either 0 or 2.

Figure~\ref{fig:book-obstruction} illustrates the two configurations.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
    vertex/.style={circle,fill=black,inner sep=1.7pt},
    hub/.style={circle,fill=hubblue,inner sep=2pt},
    spoke/.style={draw=black!60,line width=.7pt}]
  \begin{scope}[xshift=1.5cm]
    \node at (0,2.45) {Observation graph $B_2$};
    \coordinate (a) at (-.9,-.55);
    \coordinate (b) at (.9,-.55);
    \coordinate (vone) at (-1.15,1.1);
    \coordinate (vtwo) at (1.15,1.1);
    \draw[spoke] (a)--(vone)--(b)--(vtwo)--(a);
    \draw[hubblue,line width=1.2pt] (a)--(b)
      node[midway,below=3pt] {$b_{ab}=1/4$};
    \node[hub,label=below left:$a$] at (a) {};
    \node[hub,label=below right:$b$] at (b) {};
    \node[vertex,label=above:$v_1$] at (vone) {};
    \node[vertex,label=above:$v_2$] at (vtwo) {};
    \node at (0,-1.3) {Four spoke targets equal $1$};
  \end{scope}
  \begin{scope}[xshift=6.2cm,yshift=-.55cm]
    \node at (0,3) {Planar teacher};
    \coordinate (xa) at (-.55,0);
    \coordinate (xb) at (.55,0);
    \coordinate (xv) at (0,{2.2*sqrt(15)/4});
    \draw[spoke] (xa)--(xv)--(xb);
    \draw[hubblue,line width=1.2pt] (xa)--(xb);
    \node[hub,label=below left:$a$] at (xa) {};
    \node[hub,label=below right:$b$] at (xb) {};
    \draw[fill=white,line width=.6pt] (xv) circle (3pt);
    \node[vertex,label=above:{$v_1,v_2$}] at (xv) {};
    \node at (0,-.75) {$F_b=0$};
  \end{scope}
  \begin{scope}[xshift=10.3cm,yshift=-.55cm]
    \node at (1.05,3) {Collapsed local minimum};
    \coordinate (ya) at (0,0);
    \coordinate (yvone) at (2.2,0);
    \coordinate (yvtwo) at (0,2.2);
    \draw[spoke] (yvone)--(ya)--(yvtwo);
    \draw[hubblue,fill=white,line width=.8pt] (ya) circle (3.5pt);
    \node[hub,label=below left:{$a,b$}] at (ya) {};
    \node[vertex,label=below:$v_1$] at (yvone) {};
    \node[vertex,label=above:$v_2$] at (yvtwo) {};
    \node at (1.05,-.75) {$F_b=1/32$};
  \end{scope}
\end{tikzpicture}
\caption{The book obstruction, illustrated for $m=2$. The middle panel
has hubs $(\pm1/4,0)$ and coincident leaves $(0,\sqrt{15}/4)$.
The right panel has coincident hubs at the origin and leaves $e_1,e_2$:
all spokes fit, but the hub edge collapses. Both configuration panels
are drawn to the same metric scale. For general $m$, the same mechanism
uses $m$ orthonormal leaf vectors in dimension $m$.}
\label{fig:book-obstruction}
\end{figure}

\emph{The bad local minimum.}
With \(h=y_a-y_b\), \(z_i=y_{v_i}-(y_a+y_b)/2\), the \textbf{unhalved}
energy has the exact expansion

\[
2F_b(Y)=r^2+2h^\top(\sum_i z_i z_i^\top-rI)h+\|h\|^4+2\sum_i(\|z_i\|^2+\|h\|^2/4-1)^2.
\]

In dimension \(d=m\), take \(h=0\) and \(z_i=e_i\). The matrix in
parentheses is \((1-r)I\succ0\); the same inequality persists in a
neighborhood. The expansion proves a genuine nonglobal local minimum
with \(F_b=r^2/2>0\).

\emph{Sharpness of the threshold.}
Theorem~\ref{thm:cycle} gives the all-higher-dimensions
benign/SOSP threshold \(m+1=n-1\) for this instance, and also gives the
same sharp worst-case threshold over target vectors. Its exact
realization dimension is 2.
\end{proof}

The local minima need not be strict modulo rigid motions: relative leaf
rotations give flat directions.

\section{A bounded-degree obstruction with planar targets}\label{theorem-c-bounded-degree-and-bounded-treewidth-do-not-suffice-even-with-planar-consistent-data}

\begin{theorem}[Bounded-degree obstruction]\label{thm:sparse}
For each integer \(d\ge2\), there is a graph with
\(6d\) vertices, maximum degree 3, treewidth at most 4, and exactly
realizable planar squared-distance targets, for which the squared-stress
objective has a nonglobal local minimum in dimension \(d\).
\end{theorem}

\subsection{Graph and targets}\label{graph-and-targets}

Figure~\ref{fig:degree-three} shows a member of the graph family.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
    backbone/.style={circle,fill=black,inner sep=1.8pt},
    auxiliary/.style={circle,inner sep=2pt}]
  \foreach \i in {0,...,5} {
    \coordinate (a\i) at ({1.55*\i},.9);
    \coordinate (b\i) at ({1.55*\i},-.9);
    \coordinate (c\i) at ({1.55*\i},0);
    \draw[black!55,line width=.7pt] (a\i)--(c\i)--(b\i);
  }
  \foreach \i in {0,...,4} {
    \pgfmathtruncatemacro{\j}{\i+1}
    \draw[hubblue,line width=1pt] (a\i)--(a\j);
    \draw[hubblue,line width=1pt] (b\i)--(b\j);
  }
  \draw[crossorange,dashed,line width=1pt,rounded corners=5pt]
    (a5)--(8.35,1.3)--(8.35,1.9)--(-.85,1.9)--(-.85,-.5)--(b0);
  \draw[crossorange,dashed,line width=1pt,rounded corners=5pt]
    (b5)--(8.05,-1.3)--(8.05,-1.9)--(-.5,-1.9)--(-.5,.5)--(a0);
  \foreach \i in {0,...,5} {
    \node[backbone,label=above:{$a_{\i}$}] at (a\i) {};
    \node[backbone,label=below:{$b_{\i}$}] at (b\i) {};
  }
  \foreach \i in {0,3} {
    \node[auxiliary,fill=pinred,label=right:{$c_{\i}$}] at (c\i) {};
  }
  \foreach \i in {1,4} {
    \node[auxiliary,fill=pinteal,label=right:{$c_{\i}$}] at (c\i) {};
  }
  \foreach \i in {2,5} {
    \node[auxiliary,fill=pinpurple,label=right:{$c_{\i}$}] at (c\i) {};
  }
  \node[align=center] at (3.875,-2.5) {Auxiliary directions in the bad embedding:
    \textcolor{pinred}{$e_1$},
    \textcolor{pinteal}{$e_2$},
    \textcolor{pinpurple}{$e_3$},
    \textcolor{pinred}{$e_1$},
    \textcolor{pinteal}{$e_2$},
    \textcolor{pinpurple}{$e_3$}};
\end{tikzpicture}
\caption{The degree-three construction for $d=3$, $m=2d-1=5$.
Every auxiliary vertex has degree two; every rail vertex has degree
three, including the endpoints. This is a combinatorial drawing: in
the bad embedding the two rails coincide, $y_{a_i}=y_{b_i}=i e_1$,
and $y_{c_i}-i e_1=e_{1+(i\bmod d)}$. Each coordinate direction is
pinned twice. The targets admit an exact planar realization, although
the nonglobal local minimum uses dimension $d$.}
\label{fig:degree-three}
\end{figure}

Put \(m=2d-1\). Use paths \(a_0,\ldots,a_m\) and \(b_0,\ldots,b_m\),
cross-edges \(a_mb_0,b_ma_0\), and vertices \(c_i\) each adjacent to
\(a_i,b_i\). There are \(3(m+1)=6d\) vertices. Backbone vertices have
degree 3, auxiliary vertices degree 2. A path of bags in the order

\[
B_i=\{a_0,b_0,a_i,b_i,a_{i+1}\},\quad B_i'=\{a_0,b_0,b_i,a_{i+1},b_{i+1}\}\qquad(0\le i<m)
\]

covers the backbone and cross-edges. Attach a bag \(\{a_i,b_i,c_i\}\) to
a bag containing both corresponding vertices, including at the final
index. Consecutive bags carry the same occurrence of each retained
vertex, and \(a_0,b_0\) occur throughout. This is a valid tree
decomposition of width at most 4.

Take the reference configuration in dimension \(d\):

\[
y_{a_i}=y_{b_i}=ie_1,\quad y_{c_i}=ie_1+e_{1+(i\bmod d)}.
\]

Choose \(\tau=(m^2+1/m)^{-1}\), so \(0<\tau<1\). The
squared targets are \(1-\tau\) on path edges, \(m^2+\tau/m\) on
cross-edges, and 1 on auxiliary edges. The reference value is
\(F_b(Y)=(m+1/m^2)\tau^2=1/(m^3+1)>0\).

The targets have the following exact planar teacher, with
\(s=\sqrt{1-\tau}\):

\[
x_{a_i}=(is,1/2),\quad x_{b_i}=(is,-1/2),\quad x_{c_i}=(is+\sqrt3/2,0).
\]

The squared path-edge lengths are \(s^2\), the squared auxiliary lengths are
\(3/4+1/4=1\), and the squared cross-edge lengths are
\(m^2(1-\tau)+1=m^2+\tau/m\). Thus \(F_*=0\).

\subsection{A pinned-chain estimate}

The auxiliary directions control the only potentially negative term in
an arbitrary perturbation of the reference configuration.

\begin{lemma}[Pinned-chain estimate]\label{lem:pinned-chain}
Let $d\ge2$, $m=2d-1$, and $h_0,\ldots,h_m\in\mathbb R^d$. Put
\[
 P=\sum_{i=0}^{m-1}\|h_{i+1}-h_i\|^2,\qquad
 A=\sum_{i=0}^{m}\langle h_i,e_{1+(i\bmod d)}\rangle^2.
\]
Then
\begin{equation}\label{eq:pinned-chain}
 \frac{\|h_m+h_0\|^2}{m}\le\frac34P+\frac6m A.
\end{equation}
\end{lemma}

\begin{proof}
Fix a coordinate $j+1$, where $0\le j<d$, and write its scalar sequence
as $u_0,\ldots,u_m$. Its two pinned entries are $u_j,u_{j+d}$, and
\[
 u_0+u_m=u_j+u_{j+d}
       -\sum_{i<j}(u_{i+1}-u_i)
       +\sum_{i\ge j+d}(u_{i+1}-u_i).
\]
The signed difference sum contains $d-1$ terms, so its square is at most
$(d-1)\sum_i(u_{i+1}-u_i)^2$. Apply
$(x+y)^2\le(3/2)x^2+3y^2$, taking $x$ to be that sum and
$y=u_j+u_{j+d}$. Since $(d-1)/m<1/2$, division by $m$ and
$(u_j+u_{j+d})^2\le2(u_j^2+u_{j+d}^2)$ give the claimed bound after
summing over coordinates.
\end{proof}

\subsection{Proof of the obstruction}\label{local-minimum-proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse}]
The construction above has the required degree, size, treewidth, and
planar realization. It remains to prove local minimality at the reference
$Y$ against arbitrary nearby embeddings.

\emph{Step 1. Separate the midpoint and difference terms.}
For a nearby $Y'$, set
$p_i=(y'_{a_i}+y'_{b_i})/2$, $h_i=(y'_{a_i}-y'_{b_i})/2$, and
$z_i=y'_{c_i}-p_i$. Write $E'=D_G(Y')-D_G(Y)$. The exact loss expansion is
\begin{align*}
 F_b(Y')-F_b(Y)
 &=\tfrac12\|E'\|^2
   +2\tau\left[\sum_{i=0}^{m-1}\|p_{i+1}-p_i\|^2
                    -\frac{\|p_m-p_0\|^2}{m}\right]+2\tau Q(h),\\
 Q(h)&=P-\frac{\|h_m+h_0\|^2}{m},
\end{align*}
where $P$ is as in Lemma~\ref{lem:pinned-chain}. The midpoint bracket is
nonnegative by Cauchy--Schwarz.

\emph{Step 2. Use the auxiliary measurements.}
The two auxiliary squared distances at index $i$ have difference
$-4\langle h_i,z_i\rangle$, as do the corresponding entries of $E'$.
Thus $a^2+b^2\ge(a-b)^2/2$ gives
\[
 \tfrac12\|E'\|^2\ge4\sum_i\langle h_i,z_i\rangle^2.
\]
At the reference auxiliary geometry this right-hand side is $4A$.
Lemma~\ref{lem:pinned-chain} implies $Q(h)\ge P/4-6A/m$, so
\[
 4A+2\tau Q(h)\ge(4-12\tau/m)A+(\tau/2)P.
\]
Both coefficients are positive for the chosen $\tau$. Also $P=0$ makes
all $h_i$ equal, and $A=0$ then makes that common vector zero. The
quadratic form is therefore positive definite in the full collection $h$.

\emph{Step 3. Pass to a full neighborhood.}
Positive definiteness persists when every $z_i$ is sufficiently close to
its reference value, by continuity of this finite-dimensional quadratic
form. Combining the auxiliary bound with the exact expansion gives
$F_b(Y')\ge F_b(Y)>0$ throughout a neighborhood. The planar teacher has
zero loss, so this local minimum is nonglobal.
\end{proof}

\textbf{Consequence.} No finite function of (treewidth, maximum degree,
teacher dimension) bounds the worst-case benign dimension for consistent
squared stress. To make the quantifiers precise, the graph family has
treewidth at most 4, degree 3 and teacher dimension at most 2; there are
only finitely many possible values of those three integer parameters,
while the bad optimization dimension grows unboundedly. It gives an
\(\Omega(n)\) threshold lower bound on this family; the universal
\(n-1\) upper bound follows from the usual unused-dimension stress
argument. The positive-loss gap is not uniform in \(n\) (the explicit
\(\tau\) is \(\Theta(m^{-2})\), and the cross-edge lengths grow like
\(m\)). Uniform approximate-optimality lower bounds, well-conditioned
measurements, and bounded ratios of edge lengths are not established.

\Needspace{16\baselineskip}
\section{Generic treewidth bound}\label{theorem-d-generic-treewidth-upper-bound-main-positive-theorem}

\begin{theorem}[Generic treewidth bound]\label{thm:generic}
Let \(G\) be a finite simple graph of treewidth
\(k\ge1\). For Lebesgue-almost every \(b\in\mathbb R^E\), simultaneously
for every integer \(d\ge k\), every SOSP of

\[
 F_b(Y)=\tfrac12\|D_G(Y)-b\|_2^2
\]

is globally optimal among configurations of all Euclidean dimensions.
The exceptional target set is contained in the zero locus of a nonzero
real polynomial. The edgeless case is trivial.
\end{theorem}

The targets need not be consistent. We will certify global optimality
by showing that the residual stress matrix is positive semidefinite.
Only the original edges carry targets or contribute to the loss.

\subsection{Generic fixed-stress nullity}

Write \(p=|E|\), \(D=D_G\), \(J=D'(Y)\) and \(r=D(Y)-b\). The Hessian as
an operator is

\[
 H=J^\top J+2L_r\otimes I_d.
\]

For each stationary configuration let $K=\ker L_r$, let $P_K$ be the orthogonal projection onto $K$, and write $K^d$
for matrices whose columns lie in $K$.
Define the linear operator \(\mathcal A:\mathbb S^n\to\mathbb R^E\) by
\(\mathcal A(M)_{ij}=M_{ii}+M_{jj}-2M_{ij}\). Its adjoint is
\(\mathcal A^*(w)=L_w\). Let \(\mathbb S(K)\) be the symmetric matrices
supported on \(K\), i.e.~\(P_KMP_K=M\), and set
\(s_K=\dim\mathcal A(\mathbb S(K))\).

\begin{lemma}[Generic fixed-stress nullity]\label{lem:generic-nullity}
Fix $G$ and an integer $d\ge1$. There is a nonzero polynomial
$P_d\in\mathbb Q[t_e:e\in E]$ such that, for every $b\in\mathbb R^E$
with $P_d(b)\ne0$, every stationary configuration satisfies
\begin{equation}\label{eq:hessian-kernel}
 \ker H=\ker J\cap K^d,
\end{equation}
and
\begin{equation}\label{eq:fixed-stress-nullity}
 \dim\ker H=d\dim K-s_K.
\end{equation}
For such a target, Hessian inertia is constant on every connected
set of stationary configurations with fixed measured distances.
\end{lemma}

\begin{proof}
\emph{Step 1. Lift every target direction at every stationary preimage.}
We choose the polynomial \(P_d\) so that, whenever \(P_d(b)\ne0\), every stationary \(Y\) admits
solutions \((\dot r,\dot Y)\) of
\begin{equation}\label{eq:generic-lift}
 J\dot Y-\dot r=\dot b,\qquad
 L_r\dot Y+L_{\dot r}Y=0,\qquad P_K L_{\dot r}P_K=0
\end{equation}
for every \(\dot b\in\mathbb R^p\). The dots denote solutions of linear
equations. We need no curve through the stationary point.

We use a polynomial fact, proved in Appendix~\ref{app:lifting}.
For any polynomial maps \(f\colon\mathbb R^N\to\mathbb R^m\) and
\(g\colon\mathbb R^N\to\mathbb R^p\) over \(\mathbb Q\), there is a
nonzero rational polynomial \(P\) such that
\begin{equation}\label{eq:polynomial-fact}
  f(x)=0,\quad P(g(x))\ne0
  \quad\Longrightarrow\quad g'(x)(\ker f'(x))=\mathbb R^p.
\end{equation}
This is a statement about the linearized equations even at singular
points of \(f^{-1}(0)\).

Apply \eqref{eq:polynomial-fact} with variables \(r,Y\) and \(nd\) auxiliary configurations
\(C_i\in\mathbb R^{n\times d}\), taking
\[
 f=\bigl(2L_rY,(2L_r C_i)_{i=1}^{nd}\bigr),\qquad g=D(Y)-r .
\]
These polynomials have integer coefficients. Fix any stationary preimage
with \(P_d(b)\ne0\), where \(P_d\) is the polynomial just obtained.
Choose the \(C_i\) to be a basis of \(K^d\) padded with zeros. Then
\(f=0\), and the claim gives the first two equations of
\eqref{eq:generic-lift} together with \(L_r\dot C_i+L_{\dot r}C_i=0\).
Pairing with any \(W\in K^d\) eliminates the first term by symmetry.
By linearity, \(\langle W,L_{\dot r}X\rangle=0\) for all \(W,X\in K^d\).
Taking only the first column nonzero gives the last equation of
\eqref{eq:generic-lift}. Thus the same \(P_d\) works for every stress
kernel. Its zero set is null by induction on \(p\) and Fubini's theorem,
since a nonzero coefficient in the last variable vanishes only on a null set
of the remaining coordinates and every other slice has finitely many roots.

\emph{Step 2. Identify the Hessian kernel.}
Since \(J^\top w=2L_wY\), the first two equations of
\eqref{eq:generic-lift} give
\[
 H\dot Y=J^\top(J\dot Y-\dot r)=J^\top\dot b.
\]
If \(V\in\ker H\), take its inner product with this equation and use
surjectivity in \(\dot b\) to get \(JV=0\). The Hessian formula then
gives \(L_rV=0\). Conversely these two conditions imply \(HV=0\).
This proves \eqref{eq:hessian-kernel}.

\emph{Step 3. Count the nullity at fixed stress.}
Write \(U=\mathcal A(\mathbb S(K))\). Since \(L_rY=0\), for \(W\in K^d\)
we have
\[
 JW=\mathcal A(YW^\top+WY^\top)\in U .
\]
To see that \(J(K^d)=U\), consider the space \(T\) of pairs
\((\rho,W)\) satisfying \(L_rW+L_\rho Y=0\) and \(P_KL_\rho P_K=0\).
The map \(\pi(\rho,W)=JW-\rho\) is onto by
\eqref{eq:generic-lift}. The projection \(R(\rho,W)=\rho\) has image
in \(U^\perp\) by adjointness. On \(\ker R\), the image of \(\pi\)
is exactly \(J(K^d)\). Extending a basis of \(\ker R\) to a basis
of \(T\) gives
\[
 p=\rank\pi\le\dim J(K^d)+\rank R\le s_K+(p-s_K)=p.
\]
Thus \(\dim J(K^d)=s_K\). Applying rank--nullity to \(J|_{K^d}\)
and using \eqref{eq:hessian-kernel} proves
\eqref{eq:fixed-stress-nullity}.

\emph{Step 4. Preserve inertia.}
Fix a connected set of stationary configurations with the same measured
distances and the same generic \(b\). The stress, \(K\) and \(s_K\) are
fixed, so the Hessian has constant nullity. By continuity, each nonzero
eigenvalue retains its sign locally. Constant nullity forces the remaining
eigenvalues to stay zero locally. Hence the inertia is locally constant
and therefore constant on the connected set. This is the only genericity
input needed below.

\end{proof}

\subsection{Separator rotations}

Root a width-$k$ tree decomposition and complete every bag to a clique,
obtaining a graph $G^+$ on the original vertices. Added edges carry no
targets and do not enter the loss. The bags containing a vertex $v$
form a connected subtree with a unique highest bag $B_v$. Repeatedly
delete a remaining vertex $v$ with $B_v$ as deep as possible, stopping
when at most $k$ vertices remain. If a remaining neighbor $i$
shares a bag with $v$, then $B_i$ and $B_v$ are both ancestors of that
bag. By the depth choice, $B_i$ is an ancestor of $B_v$ or equals it.
Connectedness gives $i\in B_v$. Hence in reverse order each new vertex
attaches to an earlier neighbor set that is a clique of size at most $k$.

In $G^+$ or any prefix of this order, let $B$ be a set of vertices
whose neighbors outside $B$ all lie in a nonempty set $S$ disjoint
from $B$. Call $B$ the branch and $S$ the separator. At a configuration
$Y$, fix $q\in S$ and put
\[
 A=\operatorname{span}\{y_i-y_q:i\in S\},\qquad a=\dim A.
\]
When $d-a\ge2$, an allowed motion acts on $B$ by
\[
 y_i(t)=y_q+T(t)(y_i-y_q),\qquad 0\le t\le1,
\]
and fixes all other vertices. Here $T$ is a continuous path of
orthogonal maps starting at the identity and fixing $A$ pointwise.
All completed edge distances are preserved. In particular, on a
crossing edge the outside endpoint belongs to $S$ and is fixed by the
same affine isometry as the one acting on $B$.

\begin{lemma}[Separator rotations]\label{lem:separator-rotations}
Let $d\ge k$ and $P_d(b)\ne0$, with $P_d$ from
Lemma~\ref{lem:generic-nullity}. Every allowed motion in $G^+$
starting at an SOSP of $F_b$ consists of SOSPs with the same stress.
In particular this holds for every proper rotation of the branch
fixing the separator pointwise when $d-a\ge2$.
\end{lemma}

\begin{proof}
Write $L=L_r$ and let $Z$ have rows $z_i=y_i-y_q$ on $B$ and zero
elsewhere. We apply linear maps of $\mathbb R^d$ to arrays row by row.
For any skew-symmetric map $R$ vanishing on $A$, set $W=RZ$.
On edges touching $B$ the velocity difference is $R(y_i-y_j)$,
and on all other edges it vanishes. Hence $JW=0$.
For $i\in B$, every outside neighbor lies in $S$, so
\[
 (LW)_i=R\Bigl(\sum_j L_{ij}(y_j-y_q)\Bigr)=0
\]
by $LY=0$ and $L\mathbf1=0$. As $W$ vanishes off $B$, this gives
$\langle W,HW\rangle=2\langle W,LW\rangle=0$. Positive semidefiniteness
implies $HW=0$, and thus $LW=0$ on \emph{all} vertices.

Consequently $R(LZ)_i=0$ for every such $R$ and every $i$. If
$(LZ)_i$ had a nonzero component in $A^\perp$, we could choose a
skew map rotating the plane spanned by that component and a second
orthogonal normal, with zero action on the orthogonal complement.
This uses $d-a\ge2$. Thus every row of $LZ$ belongs to $A$, and
\[
 LY(t)=LY+(T(t)-I)LZ=0 .
\]
The measured distances are fixed, so $L$ is still the stress at every
time. This proves stationarity for \emph{every} orthogonal map fixing
$A$, before invoking genericity. Along a continuous path from the
identity the configurations form a connected stationary set. Only now
do we apply Lemma~\ref{lem:generic-nullity} to preserve Hessian inertia.

To see that every proper rotation occurs as an endpoint, work on
$A^\perp$. An orthogonal map is a product of reflections. Indeed, if
it moves a unit vector $x$ to $y\ne x$, reflection with normal $y-x$
sends $y$ to $x$, and we can continue on $x^\perp$ by induction.
A proper rotation uses an even number of reflections. Each pair
$H_uH_v$ with unit normals can be joined to the identity $H_vH_v$
by moving $v$ continuously to $u$ in the first factor. The unit
sphere of $A^\perp$ is path connected since $d-a\ge2$.
Extending these paths by the identity on $A$ proves the assertion.
\end{proof}

Write $\mathcal O(Y)$ for the endpoints of all finite chains
\[
 Y=Y^{(0)}\longrightarrow Y^{(1)}\longrightarrow\cdots
       \longrightarrow Y^{(m)},\qquad m\ge0,
\]
where each arrow is an allowed motion evaluated at its current starting
configuration. Starting at an SOSP, the induction invariant is
\[
 Y^{(j)}\text{ is an SOSP for } b,\qquad
 D_{G^+}(Y^{(j)})=D_{G^+}(Y^{(0)}).
\]
It holds at $j=0$. Lemma~\ref{lem:separator-rotations} gives the first
assertion at $j+1$, and preservation of each completed edge gives the
second. The next branch may differ from the previous one. In particular,
the affine rank of every completed clique stays constant. Indeed, for any anchor $q$ in the clique,
\[
 2\langle y_i-y_q,y_j-y_q\rangle
  =\|y_i-y_q\|^2+\|y_j-y_q\|^2-\|y_i-y_j\|^2 .
\]
The right side is fixed and the Gram matrix has rank equal to the
dimension of the span of the differences. For an attachment clique $S$
put $r_S=|S|-1\le k-1$. Affine deficiency means $a<r_S$, which implies
$d-a\ge2$ for $d\ge k$. The motion lemma uses only this last
codimension condition, which may also hold at full affine rank.
If the whole separator coincides, $a=0$ and the same argument applies
for $d\ge2$. A singleton needs no rotation in the extension below.

\subsection{Stress elimination}

A \emph{flex} $W$ at $Y$ is a velocity field satisfying
$\langle y_i-y_j,w_i-w_j\rangle=0$ on every completed edge.
For a symmetric matrix $L$ put $E_L(W)=\tr(W^\top LW)$.

\begin{lemma}[Stress elimination]\label{lem:stress-elimination}
Let $d\ge k\ge1$ and let $L$ be symmetric with zero row sums and
$L_{ij}=0$ for distinct nonadjacent vertices of $G^+$. Suppose
$LY'=0$ for every $Y'\in\mathcal O(Y)$ and that every flex $W$
at each such $Y'$ satisfies
\begin{equation}\label{eq:flex-energy}
 E_L(W)\ge0,\qquad E_L(W)=0\ \Longrightarrow\ LW=0 .
\end{equation}
Then $L\succeq0$.
\end{lemma}

\begin{proof}
Induct on the number of attachments. For at most $k$ vertices there
is a unit vector $u$ perpendicular to all position differences, since
their span has dimension at most $k-1<d$. For every scalar array $x$,
$w_i=x_i u$ is a flex with energy $x^\top Lx$, proving the base case.

Let $v$ be the last vertex, $S$ its earlier neighbor clique, and $I$
the remaining vertices. We first explain how to use the hypotheses
after deleting $v$.

\emph{Lifting the branch motions.}
Each allowed motion on $I$ with branch $B$ and separator $C$ lifts
with the same separator and orthogonal path. If $B\cap S$ is empty,
leave $v$ fixed. Otherwise move $v$ with $B$. In the latter case every
$i\in S\setminus B$ is adjacent to a vertex of $B\cap S$ because $S$
is a clique, so $i\in C$. Thus all new crossing edges obey the cut
condition. The anchor and separator lie in $I$ and their positions
agree at each step. Lifting the arrows in order shows that every
configuration in the smaller orbit is the restriction of one in
$\mathcal O(Y)$.

\emph{Extending a flex.}
Fix such a lifted configuration, denoting its positions by $y_i$, and
a flex on $I$. We can extend the flex to $v$, possibly after one more
motion fixing $I$. When $S$ is empty take $w_v=0$. Otherwise for any
weights $\lambda_i$ on $S$ with sum one, set
$p=\sum_i\lambda_i y_i$ and $\bar w=\sum_i\lambda_i w_i$. Then
\begin{equation}\label{eq:clique-flex}
 \langle p-y_i,\bar w-w_i\rangle=0\qquad(i\in S).
\end{equation}
Indeed, for $\alpha=\lambda-e_i$ the left side expands to
$-\tfrac12\sum_{j,\ell\in S}\alpha_j\alpha_\ell
\langle y_j-y_\ell,w_j-w_\ell\rangle$, which vanishes on the clique.

Choose the weights so that $p$ is the orthogonal projection of $y_v$
onto $\operatorname{aff}(Y_S)$. Write $z=y_v-p\in A^\perp$ using the
separator notation above. If $z=0$, take $w_v=\bar w$. Otherwise set
\[
 U=\begin{cases}
 \operatorname{span}\{z\},& a=r_S,\\
 A^\perp,& a<r_S .
 \end{cases}
\]
Find a nonzero pair $(c,u)\in A\times U$ satisfying
\[
 \langle y_i-y_q,c\rangle+\langle w_i-w_q,u\rangle=0
                   \qquad(i\in S\setminus\{q\}).
\]
There are $r_S$ homogeneous equations in $a+\dim U\ge |S|$ unknowns.
If $u=0$, then $c\in A\cap A^\perp$, a contradiction. Rescale the pair
so $\|u\|=\|z\|$ and choose its sign so $\langle z,u\rangle\ge0$.
At full rank this forces $u=z$. In the deficient case $d-a\ge2$,
and the singleton branch $\{v\}$ can move to $p+u$. Explicitly, for
$H_x$ the reflection in $x^\perp$, take
\[
 T(t)=H_{z+t^2u}H_z .
\]
Even at $\langle z,u\rangle=0$, the normal $z+t^2u$ never vanishes,
since $\langle z,z+t^2u\rangle\ge\|z\|^2>0$. The path fixes $A$, starts at the identity, and
$H_{z+u}(-z)=u$ by equality of lengths.

At the resulting position $p+u$, use $w_v=\bar w+c$.
The equation for $q$ holds trivially. Subtracting each equation from
their $\lambda$-weighted sum gives
$\langle p-y_i,c\rangle+\langle\bar w-w_i,u\rangle=0$.
Together with \eqref{eq:clique-flex} and $u\perp c$ this gives
$\langle p+u-y_i,\bar w+c-w_i\rangle=0$ for every $i\in S$.
The motion may depend on the particular flex.

\emph{Eliminating the last row.}
Write
\[
 L=\begin{pmatrix}L_{II}&f\\ f^\top&\sigma\end{pmatrix},
 \qquad \operatorname{supp} f\subseteq S.
\]
Row sums and equilibrium imply $\sum_{i\in S}f_i(y_i-y_v)=0$.
If the differences are independent, then $f=0$ and $\sigma=0$.
Otherwise their span has dimension less than $|S|\le d$. Give $v$
a unit velocity normal to this span and all other vertices zero
velocity. This flex has energy $\sigma$, so \eqref{eq:flex-energy}
gives $\sigma\ge0$. At equality $LW=0$ forces the entire last column
to vanish. This is where the equality implication is needed.

If $\sigma>0$, put $\lambda=-f/\sigma$ and
$M=L_{II}-ff^\top/\sigma$. Row sums give $\sum_i\lambda_i=1$ and
$M\mathbf1=0$. All fill entries lie on $S\times S$, so the reduced
support condition holds. At every lifted configuration, equilibrium
gives $y_v=\sum_i\lambda_i y_i$ and $MY_I=0$. Now extend each reduced
flex without moving $v$, using $w_v=\sum_i\lambda_i w_i$ and
\eqref{eq:clique-flex}. Block multiplication yields
\[
 (LW)_v=0,\qquad (LW)_I=MW_I,\qquad E_L(W)=E_M(W_I).
\]
If $\sigma=0$, take $M=L_{II}$. Support, row sums and equilibrium
descend immediately. Extend each reduced flex as above, allowing the
extra motion of $v$. The same three identities hold regardless of its
position or velocity because its row and column are zero.

Thus \eqref{eq:flex-energy} descends to the entire smaller orbit in
both cases. Induction gives $M\succeq0$. For a positive pivot,
\[
 x^\top Lx=x_I^\top Mx_I+\sigma(x_v-\lambda^\top x_I)^2 .
\]
For a zero row only the first term remains. Hence $L\succeq0$.
\end{proof}

\subsection{Proof of the generic bound}\label{finish-theorem-d}

\begin{proof}[Proof of Theorem~\ref{thm:generic}]
Fix $d\ge k$ with $P_d(b)\ne0$, and let $Y$ be an SOSP.
Lemma~\ref{lem:separator-rotations} gives the same stress $L_r$ and
equilibrium at each configuration in $\mathcal O(Y)$. At each such
configuration every completed flex satisfies $JW=0$ on the measured
edges, so
\[
 2E_{L_r}(W)=\langle W,HW\rangle\ge0 .
\]
At equality $HW=0$ by positive semidefiniteness, whence $L_rW=0$.
The stress has zero row sums and is supported on $G\subseteq G^+$.
Lemma~\ref{lem:stress-elimination} therefore gives $L_r\succeq0$.
For any competitor $X$ in any Euclidean dimension, equilibrium gives
\[
 F_b(X)-F_b(Y)=\tr(X^\top L_rX)
            +\tfrac12\|D_G(X)-D_G(Y)\|^2\ge0 .
\]

For $d\ge n-1$ no exceptional targets are needed. Center $Y$ by
translation. If its rank is less than $d$, choose a unit normal $u$
to its rows. For arbitrary $x$, the velocities $w_i=x_i u$ satisfy
$JW=0$, so $2x^\top L_rx=\langle W,HW\rangle\ge0$. Otherwise $d=n-1$
and the columns span $\mathbf1^\perp$. Equilibrium and zero row sums
then give $L_r=0$. The same loss comparison applies.

Finally $P=\prod_{d=k}^{n-2}P_d$ is a nonzero rational polynomial,
with the empty product equal to one. Its zero set is Lebesgue null,
and off this set the conclusion holds simultaneously for every
$d\ge k$.
\end{proof}

\subsection{Gaussian point perturbations}\label{corollary-gaussian-point-perturbations-and-the-same-family-separation}

\begin{corollary}[Gaussian point perturbations]\label{cor:gaussian-points}
Let $G$ have treewidth $k\ge1$, and let $X=\bar X+\sigma Z$ be a teacher
in dimension $D$, where $\bar X$ is fixed, $\sigma>0$, and the entries
of $Z$ are independent standard Gaussians. If $D\ge k$, then almost
surely every SOSP for targets $b=D_G(X)$ is globally optimal,
simultaneously for every $d\ge k$.
For books and the sparse family of Theorem~\ref{thm:sparse}, teacher
dimension $D=2$ already suffices, with bounds $d\ge2$ and $d\ge4$,
respectively.
\end{corollary}

\begin{proof}
It suffices that every nonempty edge subset has a vertex incident to
between one and $D$ of its edges. To see this for $D\ge k$, take a
width-$k$ tree decomposition and root it. Associate to each vertex the
highest bag containing it. Among the endpoints of the chosen edges, pick
a vertex $v$ whose associated bag is deepest. Each neighbor along a
chosen edge occurs in that bag. Its own highest bag is an ancestor of
or equal to $v$'s, and they share a bag at or below $v$'s highest bag. Thus there are at most $k$ such neighbors.

We exhibit a teacher where the distance Jacobian has full row rank.
Choose distinct real numbers $t_v$ and put
$x_v=(t_v,t_v^2,\ldots,t_v^D)$. Suppose a nontrivial linear dependence
holds among the Jacobian rows. Apply the edge-subset condition to the
support of its coefficients, obtaining a vertex $v$ with neighbor set
$N$ in the support. Fix $u\in N$ and form
\[
  q(t)=(t-t_v)\prod_{w\in N\setminus\{u\}}(t-t_w)
       =\sum_{j=0}^D q_jt^j .
\]
Give $v$ velocity $(q_1,\ldots,q_D)$ and all other vertices velocity
zero. The derivative on $vw$ is $2(q(t_v)-q(t_w))$. Among the rows in
the dependence only $vu$ gives a nonzero derivative, a contradiction.
In particular a maximal minor of the Jacobian is a nonzero polynomial,
so the Jacobian has full row rank almost everywhere.

By the submersion theorem the image of $D_G$ contains a nonempty open
set. Hence the exceptional polynomial $P$ of Theorem~\ref{thm:generic}
cannot vanish throughout the image. The polynomial
$Z\mapsto P(D_G(\bar X+\sigma Z))$ is also nonzero because $\sigma>0$.
Its zero set is Lebesgue null, and the independent standard Gaussian
entries have a joint density. This proves the simultaneous conclusion
for all $d\ge k$.

For a book, removing the degree-two leaves leaves a single edge.
For the sparse graph of Theorem~\ref{thm:sparse}, removing the
degree-two auxiliary vertices leaves a cycle. Both graphs therefore
satisfy the edge-subset condition for $D=2$. Applying the same argument
with their respective width bounds $2$ and $4$ proves the planar claims.
\end{proof}

\section{A supporting degree-dependent estimate}

\begin{theorem}[Average residual bound]\label{thm:approximate}
Suppose the targets are consistent with teacher points satisfying
$\|x_i\|\le R$, the graph has maximum degree $\Delta$, and $|E|>0$.
Every SOSP in dimension $d\ge1$ satisfies
\[
 \frac{F_b(Y)}{|E|}\le18R^4\left(\frac\Delta d\right)^2.
\]
\end{theorem}

\begin{proof}
\emph{Step 1. Choose a variation in the measurement kernel.}
Let $P_i$ project onto the orthogonal complement of the span of the
incident displacements $y_i-y_j$. Then $Q_i=I-P_i$ has rank at most
$\Delta$. Let $A:\mathbb R^D\to\mathbb R^d$ have independent centered
Gaussian entries of variance $1/d$, and put $v_i=P_iAx_i$. For every
edge, its displacement is perpendicular to both $v_i$ and $v_j$; hence
$JV=0$. The SOSP Hessian inequality gives
\[
 0\le\sum_{ij\in E}r_{ij}\,\mathbb E\|v_i-v_j\|^2.
\]

\emph{Step 2. Compare its edge moments with the targets.}
Independence of the entries of $A$ gives the exact second moment
\[
 M_{ij}:=\mathbb E\|v_i-v_j\|^2
 =\frac{\tr P_i}{d}\|x_i\|^2+\frac{\tr P_j}{d}\|x_j\|^2
  -2\frac{\tr(P_iP_j)}d\langle x_i,x_j\rangle.
\]
Since $\rank Q_i\le\Delta$, we have
$0\le1-\tr P_i/d\le\Delta/d$. Also
\[
 0\le d-\tr(P_iP_j)
 =\tr Q_i+\tr Q_j-\tr(Q_iQ_j)\le2\Delta.
\]
Here nonnegativity follows from $0\le\tr(P_iP_j)\le d$, and
$\tr(Q_iQ_j)\ge0$ follows by compressing one orthogonal projector by
the other. Thus, using $b_{ij}=\|x_i-x_j\|^2$,
\begin{align*}
 |M_{ij}-b_{ij}|
 &\le\frac\Delta d(\|x_i\|^2+\|x_j\|^2)
       +\frac{4\Delta}{d}|\langle x_i,x_j\rangle|\\
 &\le\frac{3\Delta}{d}(\|x_i\|^2+\|x_j\|^2)
 \le\frac{6\Delta R^2}{d}.
\end{align*}

\emph{Step 3. Use stationarity to bound the residual.}
Stationarity under dilation gives $r^\top D_G(Y)=0$, and hence
$r^\top b=-\|r\|^2$. Write $e=M-b$. The second-order inequality is
$0\le r^\top M=-\|r\|^2+r^\top e$. Cauchy--Schwarz gives
$\|r\|\le\|e\|\le6\Delta R^2\sqrt{|E|}/d$, with the zero-residual
case immediate. Use $F_b=\|r\|^2/2$ to obtain the stated constant.
\end{proof}

The normalization by $|E|$ is essential. This is an approximate residual
bound, not exact benignness or a total-loss guarantee independent of graph
size. It is compatible with the positive-loss local minima in Theorem~\ref{thm:sparse}:
their gaps vanish with size. The result imposes no extra bound on the
student coordinates beyond second-order stationarity.

\clearpage
\appendix
\section{Lifting directions through polynomial equations}\label{app:lifting}

We prove \eqref{eq:polynomial-fact} for arbitrary polynomial maps
\(f\colon\mathbb R^N\to\mathbb R^m\) and
\(g\colon\mathbb R^N\to\mathbb R^p\) over \(\mathbb Q\). The idea is to combine hypothetical counterexamples into one whose
target coordinates satisfy no polynomial relation. We can then vary
these coordinates independently to first order.

\paragraph{A counterexample with independent target coordinates.}
Suppose the claim fails. For each finite set
\(s\) of nonzero target polynomials over \(\mathbb Q\), their product
fails the claim. Thus there are \(x_s,z_s\) with \(f(x_s)=0\), with
\(Q(g(x_s))\ne0\) for all \(Q\in s\), and with no solution \(v\) to
\[
 f'(x_s)v=0,\qquad g'(x_s)v=z_s .
\]
The tails \(\{s:s\supseteq s_0\}\) have nonempty finite intersections.
By Zorn's lemma, extend them to a maximal family with this property,
which is preserved by unions of chains. Call this family an
\emph{ultrafilter} and its members \emph{large} sets.
Maximality gives closure under
supersets and finite intersections. For any set outside the family,
some finite intersection misses it, so its complement is large.

Identify real families that agree on a large set. Pointwise arithmetic
on the resulting classes gives a field \(F\) containing the constants.
Indeed, a nonzero class has a representative nonzero on a large set,
where taking reciprocals gives an inverse. Write \(x=[x_s]\),
\(z=[z_s]\) coordinatewise and \(a=g(x)\). Then \(f(x)=0\), and
\(a_1,\ldots,a_p\) are algebraically independent over \(\mathbb Q\)
since each nonzero \(Q\) satisfies \(Q(g(x_s))\ne0\) on the tail for
\(\{Q\}\).

\paragraph{Lifting the target coordinates.}
We use the following instance of formal smoothness. In the dual numbers
\(F[\varepsilon]/(\varepsilon^2)\) there is a ring embedding \(\sigma\)
of \(F\) reducing to the identity modulo \(\varepsilon\) and sending
\(a_i\) to \(a_i+\varepsilon z_i\). Indeed, extend the \(a_i\) to a
maximal algebraically independent set by Zorn's lemma, using that each
polynomial involves only finitely many variables. Let \(\sigma\) fix
the other members. Substitution defines \(\sigma\) on the rational
function field generated by the whole set, since each denominator
\(u+\varepsilon w\) has \(u\ne0\) and inverse \(u^{-1}-\varepsilon w/u^2\).

The remaining extension is algebraic by maximality. If \(\alpha\) has
minimal polynomial \(h\) over a field already treated, applying \(\sigma\)
to the coefficients gives \(h+\varepsilon h_1\). The root
\[
 \alpha-\varepsilon\,h_1(\alpha)/h'(\alpha)
\]
of this new polynomial reduces to \(\alpha\). Indeed, substitution of
\(\alpha+\varepsilon t\) gives \(\varepsilon(h_1(\alpha)+t h'(\alpha))\).
Here \(h'\ne0\) in characteristic zero and has smaller degree than \(h\),
so \(h'(\alpha)\ne0\). Sending \(\alpha\) to this root respects every
relation, since each is a multiple of \(h\). This extends the embedding.
Compatible extensions along chains have a union, so Zorn's lemma gives
the embedding on all of \(F\).

\paragraph{Returning to real solutions.}
Write \(\sigma(x)=x+\varepsilon v\). Comparing coefficients of
\(\varepsilon\) in \(f(\sigma(x))=0\) and
\(g(\sigma(x))=a+\varepsilon z\) gives \(f'(x)v=0\) and \(g'(x)v=z\).
Choose representatives \(v=[v_s]\). Each scalar equation holds on a
large set, hence all hold together at some index because there are only
finitely many. This contradicts the choice of \(x_s,z_s\) and proves
the claim.

\clearpage
\paragraph{AI assistance and formal proofs.}
OpenAI's ChatGPT and Codex assisted with proof development, including
the stress elimination argument in Section~5, manuscript preparation,
Lean formalization, and the interactive figures. The Lean project
contains proofs of Theorems~\ref{thm:cycle}, \ref{thm:book},
\ref{thm:sparse}, \ref{thm:generic}, and~\ref{thm:approximate},
as well as Lemmas~\ref{lem:generic-nullity}--\ref{lem:stress-elimination}
and Corollary~\ref{cor:gaussian-points}.
Some proofs use different intermediate steps in Lean.

\end{document}